\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Square-Root Lower Bound for Self-Avoiding Walks},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\W}{\mathcal W}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\B}{\mathcal B}
\newcommand{\Pn}{\mathbb P_n}
\newcommand{\En}{\mathbb E_n}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title{A Square-Root Lower Bound for Self-Avoiding Walks}
\author{Samuel Korsky}
\date{December 25, 2026}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove that the mean distance between the ends of a uniformly chosen $n$-step self-avoiding walk on the square lattice is at least $c\sqrt n$ for an absolute constant $c>0$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

Let $\W_n$ be the set of $n$-step self-avoiding walks on the square lattice starting at the origin. Thus a walk $\omega=(\omega_0,\ldots,\omega_n)$ consists of $n+1$ distinct points of $\mathbb Z^2$ with $\omega_0=0$ and consecutive points at distance one. Give $\W_n$ the uniform law $\Pn$ and write $\En$ for expectation. Put
\[
 D=\lVert\omega_n\rVert_2,\qquad R=\max_{0\le i\le n}\lVert\omega_i\rVert_2.
\]
How far from the origin does the walk end on average?

\begin{theorem}\label{thm:mean}
There is an absolute constant $c>0$ such that $\En[D]\ge c\sqrt n$ for every $n\ge1$.
\end{theorem}

The question goes back to the study of polymers. In a model of a long molecular chain, two segments of the chain cannot occupy the same space. Orr~\cite{orr} and Flory~\cite{flory} studied how this restriction affects the size of the chain. On a lattice one can impose the restriction by forbidding repeated visits to a vertex. For simple random walk the root-mean-square distance between the ends is exactly $\sqrt n$. How much further does a self-avoiding walk spread?

Writing in 1961, Erd\H{o}s~\cite[p.~254]{erdos} recalled hearing the problem in 1949. He recorded two conjectures for the square lattice,
\[
 \frac{\En[D]}{\sqrt n}\longrightarrow\infty,\qquad
 \frac{\En[D]}{n}\longrightarrow 0.
\]
Duminil-Copin and Hammond~\cite[Theorem~1.1]{dch} proved the second conjecture. They showed that for each $v>0$ the probability that $R\ge vn$ decays exponentially in $n$. Arik\"ok, Panagiotis, Pischke and Powell~\cite{quantitative} gave an explicit decay rate in terms of $v$. On the square lattice, Lu's diameter bound~\cite[Theorem~B]{lu} gives $\En[D]\le n\exp(-c\sqrt{\log n})$ for some $c>0$ and all large $n$.

The first conjecture remains open. Theorem~\ref{thm:mean} bounds $\En[D]/\sqrt n$ away from zero.

In dimensions $d\ge5$, Hara and Slade~\cite{haraslade} proved that the mean squared end-to-end distance is asymptotic to a constant times $n$. In two dimensions the calculation of Nienhuis~\cite{nienhuis} predicts a size exponent of $3/4$. Jensen's enumeration~\cite{jensen} of the mean squared distance on the square lattice through length $59$ agrees closely with this prediction. On the honeycomb lattice, OpenAI~\cite[Theorem~8.2]{honeycomb} reports a mean distance of $n^{3/4+o(1)}$ along a set of lengths of natural density one.

For the square lattice, Madras~\cite[Proposition~1.1]{madras} proved
\[
 \En[D]\gg n^{1/4},\qquad (\En[D^2])^{1/2}\gg n^{1/3}.
\]
The second estimate alone does not give $\En[D]\gg n^{1/3}$, since a few walks with large displacement could account for most of the second moment. In~\cite[Theorems~1.1 and~1.2]{lower} we obtained $\En[D]\gg n^{1/3}$ for all $n$ and $\En[D]\gg n^{2/5}$ for infinitely many $n$. In~\cite[Theorem~1.1]{improved} we showed that for every $\varepsilon>0$ and all sufficiently large $n$,
\[
 \En[D]\ge n^{1/2-\varepsilon}.
\]
Theorem~\ref{thm:mean} removes the loss of $n^\varepsilon$.

A walk needs room for $n+1$ distinct vertices, so $R\gg\sqrt n$ for every walk. Yet deleting one edge of an arbitrarily long simple lattice polygon gives a walk with $D=1$. Our main estimate compares the two distances at every scale.

\begin{theorem}\label{thm:max}
There is an absolute constant $C$ such that for all $n\ge1$ and $r>0$,
\[
 \Pn(R\ge 16r)\le C\Pn(D\ge r).
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:mean} assuming Theorem~\ref{thm:max}]
All $n+1$ vertices lie in $[-R,R]^2$. Since $R\ge1$, we have $n+1\le(2R+1)^2\le9R^2$. Taking $r=\sqrt n/48$ in Theorem~\ref{thm:max} gives
\[
 \Pn(D\ge\sqrt n/48)\ge 1/C,
\]
and hence $\En[D]\ge\sqrt n/(48C)$.
\end{proof}

Integrating the tail bound gives, for every $p>0$,
\[
 \En[D^p]\le \En[R^p]\le C\,16^p\En[D^p].
\]
Thus the first conjecture recorded by Erd\H{o}s is equivalent to $\En[R]/\sqrt n\to\infty$. A walk that traverses a square row by row has $R=O(\sqrt n)$, so a packing argument alone cannot prove this.

Reflections have been used to count self-avoiding walks since the work of Hammersley and Welsh~\cite{hw}. Madras reflected the tail at a distant extremal vertex to obtain a walk with a distant endpoint. He suggested in~\cite[p.~118]{madras} that a better count of the possible preimages might improve his bound. In~\cite{improved} we bounded the proportion of walks admitting many inverse reflections. Lu~\cite{lu} used two successive reflections to count the ways of folding a bridge.

We allow a reflection before the walk reaches its rightmost vertex. If the walk visits the left, right and bottom sides of its bounding rectangle in that order, we can choose the reflections so that each image occurs at most twice. Section~\ref{sec:application} arranges the three visits using at most one preliminary reflection. Section~\ref{sec:matching} proves the counting lemma by adapting the greedy matching argument of Lu~\cite[Lemma~2.2]{renewal}.

\section{From a distant vertex to a distant endpoint}
\label{sec:application}

Use either the usual orthonormal axes or the diagonal axes obtained by a $45^\circ$ rotation. We may interchange the axes and change their signs independently. Write $(x_k,y_k)$ for the coordinates of $\omega_k$. The extrema of $x$ give the left and right sides of the bounding rectangle, and those of $y$ give the bottom and top.

Let $r_i\omega$ be the walk obtained by reflecting the tail from vertex $i$ onwards in $x=x_i$. This preserves the lattice and sends the endpoint to $(2x_i-x_n,y_n)$. Call the reflection \emph{simple} if $r_i\omega$ is self-avoiding.

\begin{lemma}\label{lem:fold}
Fix the axes and $b\ge0$. Let $\F\subseteq\W_n$ be a family of walks whose bounding rectangles have positive width. Suppose that each walk visits the left, right and bottom sides in this order at three strictly increasing vertex times, and that $\max_k x_k\ge x_0+b$. For each walk we can choose a time $i$ strictly between a visit to the left side and a later visit to the bottom side, with $x_i\ge x_0+b$, so that all the reflections $r_i\omega$ are simple and no image occurs more than twice.
\end{lemma}

The three visits need not be first visits. At the specified visit to the right side the reflection is always simple, since the two pieces then lie in opposite closed half-planes and points on the line are fixed. The freedom to choose an earlier cut is what lets us control the number of preimages.

\begin{proof}[Proof of Theorem~\ref{thm:max}]
Fix $r>0$ and let $\G=\{\omega\in\W_n:D\ge r\}$. We can choose the axes for each walk and read it in either direction, translating its start to the origin. There are $16$ choices of ordered signed axes and two directions. Apply Lemma~\ref{lem:fold} separately for each choice. Since each choice is reversible, no image occurs more than $64$ times.

Call a side \emph{distant} if its distance from the starting point is at least $2r$. For each of the two rectangles, list its four sides in order of first visit, breaking ties arbitrarily. Let $\B$ consist of the walks in $\G$ together with those for which a distant side comes second or third on at least one list. In particular, any walk with three distant sides in one rectangle belongs to $\B$.

We first show that $|\B|\ll|\G|$. Take a walk in $\B\setminus\G$ and call the chosen distant side the right side. Its first visit is at an internal vertex since $D<r$. This visit cannot tie the first visit to another side. Indeed, the incoming step increases $x$. In the usual axes it leaves $y$ unchanged. In the diagonal axes the next step decreases $x$ and must have the same $y$-increment as the incoming step to avoid retracing it. In this case $y$ is strictly between its values at the neighbouring vertices.

The first right visit therefore lies strictly between the first left visit and the first visit to one of the other two sides. Call that side bottom and reverse the walk if necessary. The right side is at least $r$ from either end, so we may apply Lemma~\ref{lem:fold} with $b=r$. Each image belongs to $\G$, since
\[
 2x_i-x_n-x_0=2(x_i-x_0)-(x_n-x_0)>r.
\]
Thus $|\B\setminus\G|\le64|\G|$.

Now take a walk with $R\ge16r$ outside $\B$. We shall reflect it to make three sides distant. Choose axes $X,Y$ in which both coordinates of a farthest vertex exceed $6r$. Indeed, one of the eight quadrant bisectors is within $\pi/8$ of the direction of the vertex, and $16\sin(\pi/8)>6$.

We can arrange that \emph{every} top visit has $X>3r$. In the other rectangle the side where $(X+Y)/\sqrt2$ is largest is distant. At most one of the sides corresponding to $\pm(Y-X)/\sqrt2$ can be distant, since otherwise we have three. Interchanging $X,Y$ if necessary, we get $Y-X<2\sqrt2\,r<3r$ throughout the walk. The assertion follows since $\max Y>6r$.

In the $X,Y$ rectangle the right and top sides are distant. They must therefore come first and last on the list, in some order. The first visit to the left side lies strictly between these visits. Reading the walk in the appropriate direction, we obtain the order right, left, top. For $x=-X$ and $y=-Y$ this is precisely the order in Lemma~\ref{lem:fold}.

Apply the lemma with $b=0$, measuring $X,Y$ from the chosen starting point. This changes each coordinate by less than $r$, since $D<r$. The cut is now at $X_i\le0$, between some right visit $P$ and some top visit $Q$. We still have $X(P)>2r$ and $X(Q)>2r$. As in Figure~\ref{fig:preliminary}, the reflection fixes $P$ and sends $Q$ to $(2X_i-X(Q),Y(Q))$. Its new first coordinate is less than $-2r$ and its height is still greater than $5r$. Thus the image has three distant sides and belongs to $\B$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.55pt,y=3.55pt,line join=round,line cap=round,every node/.style={font=\small}]
\foreach \offset/\dir in {0/1,84/-1}{
\begin{scope}[shift={(\offset,0)}]
\draw[black!55,thin,densely dashed] (0,-4.1) -- (0,21.4);
\draw[line width=.95pt] (3,0) -- (36,0) -- (36,-3) -- (0,-3) -- (0,1) -- (\dir*33,1) -- (\dir*33,21) -- (\dir*29,21) -- (\dir*29,2) -- (\dir*3,2);
\draw[-{Stealth[length=4.5pt,width=3.8pt]},thick] (12,0) -- (19,0);
\draw[-{Stealth[length=4.5pt,width=3.8pt]},thick] (\dir*33,9) -- (\dir*33,13);
\fill (3,0) circle(1.32pt) (\dir*3,2) circle(1.32pt) (0,-3) circle(1.6pt);
\node[below] at (0,-4) {$i$};
\node[right] at (36,0) {$P$};
\node[above] at (\dir*33,21) {$Q$};
\end{scope}}
\draw[-{Stealth},semithick] (39,8) -- (46,8);
\end{tikzpicture}
\caption{Reflecting the tail at $i$ fixes $P$ and moves $Q$ to the left without changing its height.}
\label{fig:preliminary}
\end{figure}

There are at most $64|\B|$ such walks outside $\B$. Consequently
\[
 |\{\omega\in\W_n:R\ge16r\}|\le65|\B|\le65^2|\G|.
\]
Dividing by $|\W_n|$ proves the theorem.
\end{proof}

\section{Matching walks to their reflections}
\label{sec:matching}

We try the cuts in chronological order. A walk could lose its image at the right side to another walk at an earlier cut. We will show that whenever this threatens to happen, the earlier cut gives the walk another image.

For the proof of Lemma~\ref{lem:fold}, translate each walk so that the lower left corner of its rectangle is $(0,0)$. This fixes the translation uniquely, and translating its start back to the origin recovers the walk. Let $p$ be the first visit to $x=0$ and $q$ the last visit to $y=0$.

We use only cuts $p<i<q$ for which $r_i\omega$ is simple and stays in the first quadrant. Such a reflection preserves $p$ and all the $y$-coordinates, hence also $q$. The lower left corner of the new rectangle is therefore still $(0,0)$.

Join successive vertices by straight segments. We call such a cut \emph{admissible} if it also satisfies the following local condition. In the usual axes the step out of $i$ must be vertical. We cut at its midpoint, since reflection fixes this edge pointwise. In the diagonal axes the two steps at $i$ must have equal $y$-increments, and we cut at $i$ itself. Thus $y$ is strictly monotone near the cut. Both the local condition and the direction of the cut, up or down, depend only on the $y$-coordinates.

Call $i$ a \emph{prefix maximum} if $x_i=\max_{k\le i}x_k$ and a \emph{suffix maximum} if $x_i=\max_{k\ge i}x_k$. The first right visit after $p$ is both. It occurs before $q$ by hypothesis and is admissible. Indeed the walk enters from the left and cannot retrace its last step, which gives the local condition in either pair of axes. Reflection at this visit is simple and only increases the $x$-coordinates of the reflected piece.

The next lemma lets us exchange two cuts that give the same image. Its proof uses the double reflection of~\cite[Lemma~3.1]{improved}. See also Lu~\cite[Lemma~2.1]{renewal}.

\begin{lemma}\label{lem:exchange}
Let $s,t$ be walks as above with admissible cuts $i$ on $s$ and $j$ on $t$ in the same vertical direction, where $i<j$. Suppose $i$ is a prefix maximum of $s$, $j$ is a suffix maximum of $t$, and $r_i s=r_j t$. Then $i$ is an admissible prefix maximum of $t$, $j$ is an admissible suffix maximum of $s$, and $r_i t=r_j s$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:fold} assuming Lemma~\ref{lem:exchange}]
We adapt the matching argument of Lu~\cite[Lemma~2.2]{renewal}. Split $\F$ into two classes according as the first visit to the right side after $p$ is an upward or a downward cut. We match the walks of each class to distinct images using only admissible cuts of that direction.

Fix a class and process $i=1,\ldots,n-1$ in order. In round $i$ consider each unmatched walk $s$ for which $i$ is an admissible prefix maximum of the chosen direction and $x_i(s)\ge x_0(s)+b$. Match $s$ to $r_i s$ if this image is unused. There is no conflict within a round, since $r_i$ is an involution.

We claim that whenever a walk $t$ is still unmatched after a round, $r_j t$ is unused for every later admissible \emph{suffix} maximum $j$ of the chosen direction. We impose no threshold on $x_j(t)$ in this claim.

Initially all images are unused. Suppose the claim first fails in round $i$. Then some walk $s$ has just taken the image $r_i s=r_j t$ for such a $j>i$, leaving $t$ unmatched. By Lemma~\ref{lem:exchange} we may exchange the cuts. In particular $i$ is an admissible prefix maximum of $t$, and it meets the threshold since $s,t$ agree through $i$. The other image is
\[
 r_i t=r_j s.
\]
It was free at the start of round $i$, by the claim applied to $s$ and its later suffix maximum $j$. Thus $t$ too would have been matched in this round, a contradiction.

The first right visit after $p$ is a suffix maximum, so its image remains free until that round if the walk is still unmatched. It is also a prefix maximum meeting the threshold, so the walk is matched by then. This gives at most one preimage per class.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:exchange}]
On step sequences, $r_i$ negates the $x$-increments after step $i$. Thus the reflections are commuting involutions. From $r_i s=r_j t$ we obtain
\[
 t=r_i r_j s,\qquad r_i t=r_j s.
\]
In particular $s,t$ agree through $i$ and are translates from $j$ onwards, so the two maximum conditions transfer. The common image shows that $s,t$ have the same $p,q$ and the same $y$-coordinates. Thus the local conditions hold at both cuts on both walks.

Split $w=r_i t=r_j s$ at the two cuts $A,B$ into arcs $U,V,W$. Put $a=x(A)$ and $c=x(B)$. Reflect $U$ in $x=a$ and $W$ in $x=c$ to obtain $U^*$ and $W^*$ respectively. The walks
\[
 UVW^*=s,\qquad U^*VW=\text{the reflection of all of }t\text{ in }x=a
\]
are simple. The prefix maximum on $s$ gives $x\le a$ on $U$. The suffix maximum on $t$ gives $x\ge c$ on $W$, since the whole of $t$ has been reflected. Now $UV$ lies in the quadrant, so $c\ge0$ and $w$ stays in the quadrant. Also $U$ touches $x=0$ at time $p$ and $W$ touches $y=0$ at time $q$.

Since $UV$ and $VW$ are simple, it remains to rule out an intersection of $U$ and $W$. For this we construct the two paths in Figure~\ref{fig:paths}.

From $A$ go a small distance $\delta$ to the right and follow $U^*$ backwards, shifted $\delta$ to the right, as far as time $p$. From $B$ go $\delta$ to the left and follow $W^*$ forwards, shifted $\delta$ to the left, as far as time $q$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=13.8mm,y=8.3mm,line join=round,line cap=round,every node/.style={font=\small}]
\draw[black!50,densely dotted,thin] (0,-.1)--(0,3.35) (6,-.1)--(6,3.35);
\draw[black!50,thin] (-.75,0)--(6.68,0);
\node[below] at (0,0) {$x=0$};
\node[below] at (6,0) {$x=2a$};
\node[right] at (6.68,0) {$y=0$};
\draw[line width=1.1pt] (0,3)--(3,3)--(3,2)--(1,2)--(1,1)--(2,1)--(2,0);
\draw[thick,-{Stealth[length=5pt,width=5pt]}] (.4,3)--(1.1,3);
\draw[thick,-{Stealth[length=5pt,width=5pt]}] (2.36,2)--(1.7,2);
\draw[thick,-{Stealth[length=5pt,width=5pt]}] (1.15,1)--(1.7,1);
\draw[thick,dashed,-{Stealth[length=5pt,width=5pt]}] (3,2.5)--(3.35,2.5)--(3.35,3)--(6.35,3);
\draw[thick,dashed,-{Stealth[length=5pt,width=5pt]}] (1,1.5)--(.65,1.5)--(.65,1)--(-.35,1)--(-.35,0);
\fill (0,3) circle(1.6pt) (2,0) circle(1.6pt) (3,2.5) circle(1.8pt) (1,1.5) circle(1.8pt);
\node[left] at (3,2.5) {$A$};
\node[right] at (1,1.5) {$B$};
\node[above] at (1.55,3) {$U$};
\node[above] at (1.95,2) {$V$};
\node[right] at (2,.55) {$W$};
\node[above] at (4.68,3) {shifted $U^*$};
\node[anchor=west] at (.06,.48) {shifted $W^*$};
\end{tikzpicture}
\caption{The two paths from $A$ and $B$ for a walk $w=UVW$ with two downward cuts.}
\label{fig:paths}
\end{figure}

Both paths avoid $w$ after departure. Indeed, the shifts separate the first path from $U$ and the second from $W$. By simplicity of $U^*VW$ and $UVW^*$, the unshifted $U^*$ meets $VW$ only at $A$, and $W^*$ meets $UV$ only at $B$. Near each join the incident arcs lie on opposite sides of the horizontal line through the join, since $y$ is locally strictly monotone there. Away from the joins the disjoint pieces have positive distance by compactness. Thus a sufficiently small $\delta$ works.

Suppose now that $U$ meets $W$. Take the last such contact along $U$. Following $w$ from this point through $A$ and $B$ back to it gives a simple polygon, since $UV$ and $VW$ are simple and the chosen portion of $U$ has no further contact with $W$.

Both paths reach the exterior. The first ends at $x=2a+\delta$, beyond the polygon, since $x\le a$ on $U$ and $VW$ lies in the reflection of $t$ in $x=a$, where $x\le2a$. The second ends on $y=0$, outside the interior of any polygon in the first quadrant.

The polygon passes through $A$ and $B$ in the same vertical direction. Thus a step to the right at $A$ and a step to the left at $B$ lead to opposite sides of the oriented polygon. One path enters the interior and reaches the exterior without meeting the polygon again, contradicting the Jordan curve theorem.
\end{proof}

\end{document}